\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Sparse criteria for proofs over finite fields}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Structural Complexity of Mathematical Methods: Method Bases, Certified Interaction, and Sparse Criteria for Short Proofs},
  pdfkeywords={proof complexity, polynomial calculus, clause exchange, method bases, feasible disjunction}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}
\newcommand{\PCR}{\mathsf{PCR}}
\newcommand{\Int}{C_{\mathrm{int}}}
\newcommand{\Ind}{C_{\mathrm{ind}}}
\newcommand{\Case}{C_{\mathrm{case}}}
\newcommand{\Hyb}{C_{\mathrm{hyb}}}
\newcommand{\cost}{\mathcal C}
\newcommand{\Feas}{\mathcal F}
\newcommand{\Base}{\mathcal B}
\newcommand{\ddc}{\mathfrak d}

\newcommand{\FF}{\mathbb F}
\newcommand{\red}{\operatorname{red}}
\newcommand{\lin}{\operatorname{span}}
\newcommand{\dom}{\operatorname{dom}}

\newcommand{\res}[2]{#1\!\upharpoonright_{#2}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\rh}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}

\setlist{itemsep=2pt,topsep=4pt}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.1em}
\allowdisplaybreaks[2]
\begin{document}
\title{Structural Complexity of Mathematical Methods\\[4pt]
\large Method Bases, Certified Interaction, and Sparse Criteria for Short Proofs}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
Which finite fields suffice to refute a family of Boolean formulas by polynomial-size proofs?
We study polynomial calculus with resolution in a model where a prover can send a clause
by deriving a contradiction under its falsifying assignment. The sender pays for the entire certificate.
A dictionary is a set of literal monomials shared by the fields.
We give a polynomial-time linear test for a supplied dictionary. If \(s\) is the least
cost of a refutation by a list of certified clauses and \(M\) is the least size of
a dictionary passing the test, then \(M\le 1+2s\) and \(s\le C(1+M)^5\).
These bounds preserve prescribed sending rounds and a public width cap.
For a conjunction on disjoint variables the optimum is the smaller of the two
dictionary sizes. We extend this projection argument to obtain a lower bound
from assignments of clauses to variable blocks. With unrestricted exchange,
for explicitly listed path clauses of a directed acyclic graph, the bound equals
a local threshold that yields a global dictionary with at most linear overhead
in the input length. On a fixed dictionary of 419 monomials, a single unit clause
allows two fields to detect a contradiction that neither detects alone.
\end{abstract}


\section{Introduction}\label{sec:intro}

Suppose a Boolean formula \(F\) forces \(p=0\) by a short argument
modulo two and \(p=1\) by a short argument modulo three. To combine the
arguments it suffices to pass the unit clause \(\neg p\). Its sender
must refute \(F\) under \(p=1\). The recipient can then use \(\neg p\)
as a premise in its own field. Section~\ref{sec:example} gives an example
in which this one message changes the outcome of a prescribed linear test.

We ask which sets of fields suffice for polynomial-size refutations
of a family of formulas in conjunctive normal form (CNF). We call an
inclusion-minimal such set a \emph{method basis}. Here a method is
polynomial calculus with resolution (PCR) over a specified finite field.
The definition depends on how the methods can cooperate. Choosing a field
after a case split and sending an intermediate clause are two different
permissions.

Our main device is a \emph{dictionary}, a set of monomials representing
partial Boolean assignments. Each field has its own linear space on
this set. A monomial in the space certifies that the corresponding
assignment is impossible. Fields share these exclusions, while
coefficients and linear combinations stay within one field. The dictionary
can contain a long monomial and omit almost all its divisors. We show
that a small dictionary suffices to specify that a short proof exists,
without specifying coefficients, individual messages or the order of
inferences.

\subsection{Results}
Let \(S\) be a nonempty set of allowed fields. The quantity \(\ddc_S(F)\)
is the smallest number of monomials needed for the test to detect a
contradiction. Sections~\ref{sec:model} and~\ref{sec:dict} specify the
proof costs and the test. There are three main results.

\rh{Proof size} Theorem~\ref{thm:size} gives polynomial bounds in both
directions between dictionary cardinality and the total cost of an interactive
refutation. The test on a supplied dictionary takes polynomial time. It
permits cancellations outside the chosen set, even though the proof it
produces pays for every intermediate line. Allowing adaptive branches with
access to ancestor clauses preserves polynomial feasibility when exchange
is unrestricted (Proposition~\ref{prop:flatten}).

\rh{Failure and composition} Theorem~\ref{thm:dual} characterizes failure
by linear maps with field-specific values. The zero labels satisfy the
communication rules. Tensoring the maps separately in each field proves
that for disjoint variable sets,
\[
 \ddc_S(F_X\sqcup F_Y)=\min\{\ddc_S(F_X),\ddc_S(F_Y)\}.
\]
The same equation holds with a prescribed schedule and width cap.
Theorem~\ref{thm:projection} shows that at least one projection of
\emph{any} detecting dictionary detects on its own input. For a choice
between two guarded subproblems, the corresponding operation is a maximum
up to a constant factor (Proposition~\ref{prop:selector}).

\rh{A local criterion} Split the variables into blocks. Assign every
clause to a block that it meets, retaining only the literals in that block.
For each assignment of clauses take the cheapest resulting block, then
maximize this cost over assignments. Theorem~\ref{thm:allocation} shows
that the resulting number \(\Lambda\) lower-bounds the global dictionary
cost. In the path presentations of Theorem~\ref{thm:path}, with \(n\)
bits and \(L\) written literal occurrences,
\[
 \Lambda\ \le\ \ddc_S(F)\ \le\ 1+2n+L\Lambda .
\]
Given the local minimum tests, a reverse traversal identifies the exact
local threshold \(\Lambda\).
The upper bound counts prefixes, so the exponent in the polynomial
comparison is independent of the depth of the graph.

\subsection{Relation to previous work}\label{sec:prior}

Clegg, Edmonds and Impagliazzo~\cite{CEI} introduced polynomial calculus
and its connection to bounded-degree proof search. We use the twin
variables of polynomial calculus with resolution (PCR) as in
Alekhnovich, Ben-Sasson, Razborov and Wigderson~\cite{ABRW}.
The dictionary counts a global set of available monomials. Monomial
space measures how many monomials must be in memory at one time
\cite{ABRW,GKT}. A dictionary also differs from the list of monomials
that occur in the resulting derivation, since the derivation may leave
the dictionary during a multiplication.

The closest antecedent is Hakoniemi's feasible interpolation theorem
for polynomial calculus~\cite[Section~3]{Hak}. He defines proofs over a
chosen monomial set \(T\), allows the additional monomials obtained by
one variable multiplication, and uses reduction operators on the resulting
spaces. His Theorem~3 takes the monomials occurring in a refutation
on disjoint variables and obtains a refutation of one component over
the corresponding projection. His Section~3.3 gives
polynomial-time search over the supplied set for a finite field.
We use both the fixed-set viewpoint and the product argument from that work.

Hakoniemi's set contains all input monomials. Our test acts on
reduced, consistent literal products, with the
complement equations kept as generators. It can omit unused axioms and
can multiply by an entire retained product when the result returns to
the chosen space. Outside terms with the same product have to cancel for
each multiplier separately. For several fields we must preserve
the transfer of individual exclusions under projection, with the same
permitted senders, publication times and width cap. The local allocation
bound and its converse for path presentations apply these projections
to clauses that can meet several blocks.

Reduction operators already yield degree lower bounds for polynomial
calculus in work of Razborov~\cite{Raz}. Conneryd, Ghannane and
Pang~\cite[Lemma~2.3 and footnote~6]{CGP} discuss the converse for
a degree bound. Section~\ref{sec:dual} formulates the obstruction for
arbitrary sparse dictionaries. It records collisions of products outside
the dictionary separately for each multiplier and tracks which zero
labels must pass between fields.

The dependence of proof complexity on characteristic is also well
established. Buss, Grigoriev, Impagliazzo and Pitassi~\cite{BGIP}
proved degree gaps for distinct primes. Berkholz and Grohe~\cite{BG}
combine constraints modulo two and modulo three to obtain lower bounds
simultaneously over prime fields. In the setting of constraint satisfaction,
Lichter and Pago~\cite{LP} combine two Tseitin systems of distinct prime
moduli by a disjunction construction. Our finite example asks a different
question. Keeping the allowed monomials fixed, how much communication
is needed to pass the test?

Cooperation between reasoning procedures has a long history
\cite{NO}. Related proof models include the theory lemmas of
Robere, Kolokolova and Ganesh~\cite{RKG} and the combination of polynomial
calculus with \(k\)-DNF resolution studied by Galesi and Lauria~\cite{GL}.
In our model every exported clause carries its own charged PCR
certificate on the original bits. Finally, de Rezende et al.~\cite{Auto}
show hardness of automating algebraic proofs, including ordinary
polynomial calculus with twin variables. Our search algorithm receives
a dictionary as part of its input. It gives no general procedure to
choose a small dictionary in polynomial time.

\Needspace{8\baselineskip}
\section{Methods and certified clauses}\label{sec:model}

\subsection{Local proofs}
An input \(F\) is a CNF on \(n\) Boolean variables. Write \(N\) for the sum
of the number of variables, clauses and literal occurrences. We treat clauses
as sets of literals, discard tautologies and remove duplicate clauses. Public clauses likewise have no repeated or complementary literals. For a partial assignment \(\rho\), the restriction \(\res F\rho\)
drops satisfied clauses and deletes false literals from the others.
The empty clause is denoted by \(\square\). By a method we mean
\(\PCR_K\) for one of a fixed finite list of finite fields \(K\).
We identify a set of methods with the corresponding set \(S\) of fields.
Unless explicitly stated, \(S\ne\varnothing\).

For bit \(i\), PCR has two formal indeterminates \(x_i,\bar x_i\) and axioms
\[
 x_i^2-x_i=0,\qquad \bar x_i^2-\bar x_i=0,\qquad
 x_i+\bar x_i-1=0 .
\]
For a literal \(\ell\) its false indicator \(z_\ell\) equals \(\bar x_i\)
if \(\ell=x_i\), and \(x_i\) if \(\ell=\neg x_i\). Clause \(C\) supplies
\(P_C=\prod_{\ell\in C}z_\ell=0\), with \(P_\square=1\).
A line \(f\) denotes the equation \(f=0\). Besides premises, the rules are
\(f,g\mapsto af+bg\) over \(K\) and \(f\mapsto zf\) for a single formal
indeterminate \(z\). A refutation ends in \(1\). Lines can be reused.

Every line, including each premise used as a line, costs one plus the
number of its nonzero monomials in expanded form. Powers count towards
formal degree. A monomial occurrence costs one regardless of its degree.
These are arithmetic size conventions. Variable indices and the input
description are accounted for separately when discussing algorithms.
All fields are fixed, so scalar operations have bounded cost.

\subsection{Proof mechanisms and schedules}
A certificate for \(C\) is a refutation in one allowed field from \(F\),
the permitted earlier clauses, and the units falsifying every literal of
\(C\). In particular the certificate for \(\square\) uses no such units.
For example, a certificate for \(x_i\vee\neg x_j\) adds the units
\(\neg x_i,x_j\) to the premises. A proof of the resulting contradiction
permits publication of the original two-literal clause.

Every certified clause costs its certificate plus \(1+|C|\). A premise
used in another certificate is charged there as a premise. The earlier
certificate need not be repeated.

\begin{definition}[Four costs]\label{def:costs}
Take the least total cost over the following proofs, with \(+\infty\) for an
empty class of proofs.
\begin{enumerate}
\item \(\Ind(F;S)\) uses a single refutation in one field.
\item \(\Case(F;S)\) uses a binary decision tree querying original bits.
At each leaf one field refutes the restricted input. The field may depend
on the leaf.
\item \(\Int(F;S)\) uses a flat list of certified clauses ending in
\(\square\). All strictly earlier clauses are available.
\item \(\Hyb(F;S)\) uses a decision tree with lists of certified clauses
at the nodes. A certificate can use the restricted input, the restricted
clauses of ancestors and the earlier clauses at the same node. Each leaf
ends with a refutation in one field. Siblings cannot import one another's
clauses.
\end{enumerate}
For trees we charge every node once, all local exports and each leaf
refutation. Only original bits may be queried or mentioned in a clause.
A query chooses a bit not yet fixed on the path. At a node we work on
the remaining bits after the path assignment.
\end{definition}

Soundness follows by induction on the certificates and the branches.
PCR is complete on contradictory Boolean inputs. For each complete
assignment multiply a violated clause axiom by the remaining factors
of the assignment indicator. This gives the indicator as a zero line.
Using \(x_i+\bar x_i=1\) combines pairs of indicators until \(1\) is derived.
This argument gives a finite proof, possibly of exponential size.

A \emph{schedule} \(\sigma=(A_1,\ldots,A_t;A_*)\) consists of \(t\ge0\)
sets of allowed senders \(A_j\subseteq S\) and a nonempty terminal set
\(A_*\subseteq S\). Every export in batch \(j\) uses a field in \(A_j\)
and only earlier batches as public premises. A final certificate for
\(\square\) in one field of \(A_*\) follows batch \(t\). Empty batches
cost nothing. An early export of \(\square\) is allowed and pays for its
own certificate. The final field must still give a refutation, which can
then just cite \(\square\).

Let \(\xi=\sigma\) for such a schedule, or \(\xi=S\) for unrestricted flat
exchange. Write \(\cost_{\xi,B}(F)\) for the flat cost when each public
clause has width at most \(B\in\{0,1,\ldots\}\cup\{\infty\}\). The cap
does not apply to input clauses. We omit it for \(B=\infty\), so
\(\cost_S(F)=\Int(F;S)\). In particular a cap of zero still permits the
empty clause. A schedule of zero batches only permits the final certificate.
The running time includes the written schedule and cap. A cap above
\(n\) may be replaced by \(n\).

\subsection{Method bases and branches}
For a family \(\boldsymbol F=(F_m)\) of contradictory inputs of length
polynomial in \(m\), define
\[
 \Feas_C(\boldsymbol F)=\{S:C(F_m;S)\le(2+m)^{O(1)}\},\qquad
 \Base_C(\boldsymbol F)=\min\nolimits_{\subseteq}\Feas_C(\boldsymbol F).
\]
The empty set of methods has infinite cost. Adding methods cannot increase
any of the four minima. Thus each feasible family is upward closed and is
determined by its antichain of inclusion-minimal members, the
\emph{method bases}. The choice of proof may depend on \(m\).
We write \(\Feas_{\mathrm{int}}\) for \(\Feas_{C_{\mathrm{int}}}\)
and likewise for the other mechanisms and for \(\Base\).

\begin{proposition}[Flattening]\label{prop:flatten}
A hybrid proof of cost \(s\) gives a flat proof of cost polynomial in
\(2+N+s\), without new variables. Consequently
\begin{equation}\label{eq:feas}
 \Feas_{\mathrm{ind}}\subseteq \Feas_{\mathrm{case}}
 \subseteq \Feas_{\mathrm{int}}=\Feas_{\mathrm{hyb}}.
\end{equation}
\end{proposition}
\begin{proof}
For a path assignment \(\rho\), let \(G_\rho\) be the disjunction of
the literals made false by \(\rho\), one per assigned bit. Read each local
conclusion on the bits still unassigned.
Replace a local export \(C\) by \(G_\rho\vee C\). The units in its
global certificate impose \(\rho\) and falsify \(C\). Every ancestor
guard is false under these units. Thus each used restricted premise
can be derived from its guarded form, or from an input clause, by
removing factors set to one. In detail, from \(zM=0\) and \(z-1=0\)
derive \((z-1)M=0\) by successive multiplications and subtract to get
\(M=0\). A fixed bit supplies \(z-1=0\) through its unit and complement
equation. Premises satisfied by the path disappear. This permits replay
of the same local certificate. If a node exports the empty clause, its guard already closes that path.

Process each node's list before its children. At a leaf the refutation
certifies \(G_\rho\). After processing both children of a query \(x\),
the clauses \(G_\rho\vee x\) and \(G_\rho\vee\neg x\) certify \(G_\rho\)
in any one field by the same simplification and the complement axiom.
The root guard is empty. There are \(O(1+s)\) replays and combinations,
each with at most polynomial overhead since every guard has length at
most \(n\). A flat proof fits at the root of a hybrid tree, and a pure
case proof is a hybrid proof. These observations give~\eqref{eq:feas}.
\end{proof}

Flattening can increase the number of batches, public width and total
message length. We use it only for unrestricted polynomial feasibility.

\rh{A common obstruction} Suppose a set of clauses contains the input
and excludes \(\square\). Assume that every allowed certificate of cost
at most \(b\) whose public premises belong to the set also has its conclusion
in the set. Induction shows that no flat refutation with every certificate
of cost at most \(b\) exists. This is a sufficient obstruction. To get an
exact test on a prescribed collection of monomials, we give each field
its own linear space and impose transfer only on clause indicators.

\Needspace{8\baselineskip}
\section{A sparse linear test}\label{sec:dict}
\subsection{Formal literal products}
A \emph{word} is a consistent partial assignment \(a\), written as the
monomial \(m_a\) containing \(x_i\) at its ones and \(\bar x_i\) at its
zeros. Its length is \(|\dom a|\). The word for the empty assignment
is \(1\). Every word is the false indicator of exactly one nontautological
clause. Work in the algebra
\begin{equation}\label{eq:ring}
 R_K=K[x_i,\bar x_i:1\le i\le n]\big/
 (x_i^2-x_i,\ \bar x_i^2-\bar x_i,\ x_i\bar x_i:1\le i\le n).
\end{equation}
Write \(\red\) for the quotient map. Products of words are their consistent
unions or zero if they conflict. Zero is never a word. The words form a
basis. For a single bit the three reduced monomials \(1,x_i,\bar x_i\)
span, and evaluation at \((0,0),(1,0),(0,1)\) proves independence over
every field. Tensoring the one-bit bases gives the assertion.

The equation \(x_i+\bar x_i-1=0\) is deliberately kept as a separate
generator. The extra evaluation point \((0,0)\) serves only to distinguish
formal basis vectors. Expanding every \(\bar x_i\) as \(1-x_i\) could
turn a single paid monomial into exponentially many terms. Conversely,
the additional identity \(x_i\bar x_i=0\) in~\eqref{eq:ring} follows in
PCR by subtracting \(x_i^2-x_i\) from \(x_i(x_i+\bar x_i-1)\).

\begin{definition}[Dictionary and native space]\label{def:native}
A dictionary \(D\) is a set of words containing \(1\). Put
\[
 d(D)=\max_{m\in D}|m|,\qquad V_{K,D}=\lin_K D,\qquad
 H_D=D\cup\{x_i,\bar x_i:1\le i\le n\}.
\]
Here \(|m|\) is word length. Let \(D_B=\{m\in D:|m|\le B\}\).
For a set \(P\subseteq D_B\) of published words let \(U_{K,D}(F;P)\)
be the least subspace of \(V_{K,D}\) containing \(P\) and the following
available input generators.
\begin{enumerate}
\item \(P_C\) for each \(C\in F\) with \(P_C\in D\).
\item \(x_i+\bar x_i-1\) whenever \(x_i,\bar x_i\in D\).
\end{enumerate}
For every \(h\in H_D\) the space must satisfy
\begin{equation}\label{eq:closure}
 f\in U_{K,D}(F;P),\qquad hf\in V_{K,D}
 \quad\Longrightarrow\quad hf\in U_{K,D}(F;P).
\end{equation}
All products here lie in~\eqref{eq:ring}.
\end{definition}

Intersections preserve the rule, so the least space exists. The support
test is applied to the sum after cancellation. For example, let
\(y,xy,z,xz\in D\) and \(xyz\notin D\). If \(y-xy+z\) belongs to the
space, the multiplier \(xz\) gives
\[
 (xz)(y-xy+z)=xyz-xyz+xz=xz.
\]
The two occurrences of the outside word cancel. Testing each summand
before multiplying the whole linear combination would miss this step. No closure of \(D\) under divisors
is required.

\subsection{Publication and detection}
Set \(P_0=\varnothing\) and \(U_K^j=U_{K,D}(F;P_j)\).
For a schedule \(\sigma\) put
\begin{equation}\label{eq:batches}
 P_{j+1}=P_j\ \cup\!
   \bigcup_{K\in A_{j+1}}(D_B\cap U_K^j),\qquad 0\le j<t .
\end{equation}
We say \(D\) \emph{detects} if \(1\in U_K^t\) for some \(K\in A_*\).
With unrestricted senders iterate full batches until \(P\) stabilizes.
Use any field in \(S\) for the final test. Equivalently, use the least
family of native closed subspaces containing the input generators in which
every word of \(D_B\) belonging to one space belongs to all. Indeed the
stabilized spaces have this property, and induction embeds every stage in
any family having it. Only individual words can be published.

Define
\begin{equation}\label{eq:opt}
 \ddc_{\xi,B}(F)=\min\{|D|:D\text{ detects }F\text{ under }\xi,B\},
 \qquad \min\varnothing=+\infty.
\end{equation}
As with proof costs we suppress \(B\) when it is infinite. Enlarging \(D\)
retains every step. Adding clauses to \(F\) can only decrease the minimum.
An input containing \(\square\) has minimum one. Otherwise \(D=\{1\}\) fails.

For soundness, take a Boolean assignment satisfying every clause whose
word lies in \(D\). In each field, evaluation at the assignment kills
the available generators and commutes with multiplication. A word takes the same Boolean value in every field, so a zero
evaluation in one field transfers to all the others. Induction shows that all the spaces
lie in the evaluation kernels. Hence detection requires the retained
clauses alone to be contradictory. In particular, if deleting a clause
makes the input satisfiable, its word must occur in every detecting dictionary.

\begin{lemma}[Checking and trimming]\label{lem:trim}
For fixed fields the detection test takes time polynomial in \(N\), the
written dictionary size and the encoding lengths of the schedule and cap. Unrestricted exchange
has at most \(|D|\) strict publication steps. Put
\[
 J(D)=\{i:x_i,\bar x_i\in D\},\qquad
 D^\circ=\{m_a\in D:\dom a\subseteq J(D)\}.
\]
If \(D\) detects then \(D^\circ\) detects under the same rule. In a minimum
dictionary every bit that occurs has both singleton words, and
\(2d(D)+1\le |D|\).
\end{lemma}
\begin{proof}
For a multiplier \(h\), send each basis word \(m\) to its reduced product
\(hm\). A column is zero or has a single one. Include one row for each
distinct nonzero product outside \(D\). On a current subspace take the
kernel of the outside rows and adjoin the inside images of a basis of
that kernel. This implements~\eqref{eq:closure} with all allowed
cancellations. Repeat sweeps through \(H_D\) to stability. Each strict
increase raises dimension, so at most \(|D|\) increases occur per
saturation. Word membership tests and~\eqref{eq:batches} are polynomial
as well. Each strict publication step adds at least one word.

Set both formal variables of each bit outside \(J(D)\) to zero. This is
an endomorphism of~\eqref{eq:ring}. None of the omitted bits had an
admitted complement equation. Every admitted generator is retained
or killed, and each multiplier survives as an allowed multiplier or
becomes zero. The image of a permitted product remains permitted when
nonzero. Each surviving publication keeps its original width and stage.
Induction preserves detection because \(1\) survives. Minimality then
forces \(D=D^\circ\), giving the counting assertion.
\end{proof}

\begin{lemma}[Restriction]\label{lem:restriction}
If \(\rho\) is a Boolean restriction, apply it to every word of \(D\)
and discard zero and duplicate images to obtain \(D_\rho\).
Detection of \(F\) by \(D\) implies detection of \(\res F\rho\)
by \(D_\rho\), with the same schedule and cap.
\end{lemma}
\begin{proof}
Set each assigned pair to \((1,0)\) or \((0,1)\) as appropriate.
The induced algebra map sends any used clause word to zero or the
restricted clause word. Complement generators survive or vanish.
The same image argument as in Lemma~\ref{lem:trim} applies, since
word length cannot increase and \(1\) is fixed.
\end{proof}

\begin{example}[The cost of retaining all divisors]\label{ex:divisors}
For \(r\ge2\) take \(x_1\vee\cdots\vee x_r\) and the units
\(\neg x_1,\ldots,\neg x_r\). Every clause is essential for contradiction.
Any detecting dictionary must include \(w_r=\bar x_1\cdots\bar x_r\),
as otherwise the available input is satisfiable. Requiring all divisors
of \(w_r\) would require \(2^r\) words. Instead take \(1\), both singleton
words per bit, and \(w_i=\prod_{j\le i}\bar x_j\) for \(2\le i\le r\).
This uses \(3r\) words. The unit and complement equations give
\(\bar x_i-1=0\). Multiplication by \(w_{i-1}\), with \(w_0=1\),
gives \(w_i-w_{i-1}=0\), so \(w_r=0\) gives \(1=0\).
This example uses a wide input clause.
\end{example}

\Needspace{10\baselineskip}
\section{Proof size and dictionary size}\label{sec:size}

\begin{theorem}[Sparse criterion for polynomial cost]\label{thm:size}
For either choice of $\xi$ and every cap $B$, the quantities $s=\mathcal C_{\xi,B}(F)$ and
$M=\ddc_{\xi,B}(F)$ are finite exactly for contradictory inputs. When finite, they satisfy
\begin{equation}\label{eq:sparse-cost}
 M\le 1+2s,\qquad s\le C(1+M)^5 .
\end{equation}
The constant $C$ is independent of the schedule, the cap and the input.
We use the line, monomial and clause costs of Section~\ref{sec:model}.
Separate charges for the input and the batch indices of retained messages
can be added to the upper bound.

Let $b$ be the maximum width of the public clauses, with $b=0$ if none
are sent. From a proof of maximum PCR degree $q$ one can
choose the dictionary in the first bound with $d(D)\le q+b$. A detecting dictionary yields a
proof with maximum degree at most $2d(D)+O(1)$ and public width at most $\min(B,d(D))$. The
simulations respect the sender and terminal permissions, with the same schedule and public cap.
In particular polynomial cardinality is necessary and sufficient for polynomial flat cost, also
for prescribed schedules. For polynomial-length inputs and unrestricted exchange with no cap, it
is equivalent to polynomial hybrid cost.
\end{theorem}
\begin{proof}
\textbf{From a proof to a dictionary.}\enspace Consider one certificate for an export $C$ in a
given flat proof and put $g=P_C$, using $g=1$ for the final certificate. Include in $D$ the
nonzero reductions of $m$ and $gm$ for each monomial occurrence $m$ of each line of this
certificate. Take the union over certificates, including $1$. In particular $g$ is present
because the conclusion is $1$. The occurrence count gives the first bound.
Each reduced product has at most $q+b$ distinct factors.

We claim that every guarded line $g\operatorname{red}(L)$ belongs to the certifying native space
with its permitted earlier premises. For an input clause or complement generator used as a line,
its unguarded terms have been retained and multiplication by $g\in H_D$ is permitted. The same
argument applies to an earlier public clause, whose monomial is available by induction. A
falsifying unit of $C$ is annihilated by $g$ because it requires the opposite literal factor in
its false monomial. The idempotence axioms reduce to zero. Linear combinations pass through the
guard, and a formal multiplication by a single literal is allowed by~\eqref{eq:closure} because
the reduced guarded conclusion is supported in $D$. This argument uses the homomorphism from the
formal polynomial ring to~\eqref{eq:ring}, even when distinct terms have the same reduced image.
The last line gives $g$ itself. Thus all these words can be published at their stipulated
stages, and the final certificate gives detection. In the unrestricted model one uses the same
induction in the stabilized spaces. Allowing $g$ as a multiplier avoided charging a separate
chain of subproducts for every guarded input line in this direction.

\rh{From a dictionary to a proof} Start with any detecting $D$. In this construction use
$M=|D|$, taking an optimum dictionary for the stated cost bound. Trim it by Lemma~\ref{lem:trim}
and still call it $D$. All retained words now have length at most $M$. We describe a charged
derivation of a basis for a single native saturation from the actual input and earlier public
clauses. Use the formal representatives $m_a$, with no substitution for $\bar x_i$. Insert at
most $M$ independent vectors. Each is an available premise or an image $hf$ selected as in
Lemma~\ref{lem:trim}, where $f$ is a linear combination of at most $M$ earlier vectors. Such a
combination costs $O((1+M)^2)$ in expanded form. Multiply it by the at most $\max(1,d(D))$
factors of $h$, one formal variable at a time. The number of terms never increases during this
multiplication. Use the selected generators and product images themselves
as basis vectors. Row reduction only selects independent images and finds
the coefficients needed to derive them.

To normalize, take each of the at most $M$ raw monomials and remove repetitions by the
idempotence equations, or erase it using $x_i\bar x_i=0$ at a conflicting bit. Each replacement
is derived by multiplying a constant-size identity by the remaining monomial and adding a scalar
multiple of it to the current line. The degree is at most $2d(D)+O(1)$. There are $O(1+M)$
replacements per monomial, each costing $O(1+M)$ including the addition to the current line.
For this count, follow each original summand separately even if two
intermediate monomials coincide. Each correction exchanges one summand
for at most one other, so every partial sum still has at most $M$ terms.
Thus one insertion costs $O((1+M)^3)$. Terms outside $D$ may occur in the computation. Their
coefficients cancel exactly at the end by the membership test in~\eqref{eq:closure}. This also
accounts for each intermediate line. The basis construction and a linear combination giving any
one requested member therefore cost $O((1+M)^4)$.

For a newly published word $g$ derive $g=0$ in its certifying field, and append the units
falsifying the clause whose false monomial is $g$. The unit and complement equations give each
factor equal to one. Successive multiplication and subtraction give $g-1=0$ within the same cost
and degree allowance. Subtract this line from $g=0$ to derive $1=0$.
For $g=1$ the original line already suffices. At each stage publish a new word only once,
choosing one of its allowed sending fields. Each derivation is replayed from input and strictly
earlier public premises, so no simultaneous publication is used within its own batch. There are
at most $M$ publications and one final native refutation, giving the second bound. If $1$ was
published earlier the final field can simply use that premise. For unrestricted communication,
publish in order of first appearance in the iteration from $P_0$. This order avoids circular use
of members of the final fixed point. The last assertion follows from
Proposition~\ref{prop:flatten} and inclusion of flat proofs in the hybrid model.
\end{proof}

A proposed dictionary can be checked in polynomial time. Finding a
minimum dictionary is a separate problem. In particular, a bound on
cardinality alone does not justify searching all words up to a fixed width.

\subsection{Reading the four costs from dictionaries}
Let \(d_K^0(F)\) denote the minimum for a schedule with zero batches
and \(A_*=\{K\}\). For each nonempty \(S\) set
\[
 a_S(F)=\min_{K\in S}d_K^0(F),\qquad
 b_S(F)=\min_T\left(|T|+\sum_{\ell\in\operatorname{Leaves}(T)}
 a_S(\res F{\rho_\ell})\right),
\]
where \(T\) ranges over decision trees on the original bits,
\(|T|\) counts nodes and \(\rho_\ell\) is the path to leaf \(\ell\).

\begin{corollary}[Feasibility of method sets]\label{cor:four}
On polynomial-length families, a set \(S\) is feasible for the independent,
pure case, flat and hybrid mechanisms exactly when, respectively,
\[
 a_S(F_m),\qquad b_S(F_m),\qquad \ddc_S(F_m),\qquad \ddc_S(F_m)
\]
are polynomially bounded in \(m\). For one available field all four
feasible families agree.
\end{corollary}
\begin{proof}
The zero-batch case of Theorem~\ref{thm:size} gives the first assertion,
up to the unit charge for the final empty clause. Apply it at each leaf
for the second. In one direction count only the monomial occurrences in the leaf
refutations in the first construction of Theorem~\ref{thm:size}. This
bounds the sum of the local dictionary sizes by the number of leaves
plus twice the total leaf proof cost.
In the other, \(\sum_\ell(1+a_\ell)^5\le(\sum_\ell(1+a_\ell))^5\),
where \(a_\ell\) is the chosen leaf cost in words.
The last two claims follow from Theorem~\ref{thm:size} and
Proposition~\ref{prop:flatten}. With just one field a publication
adds a word already in its native space. Hence \(\ddc_{\{K\}}=d_K^0\)
and~\eqref{eq:feas} gives agreement.
\end{proof}

\begin{corollary}[Fields of the same characteristic]\label{cor:prime}
Replacing each finite field by its prime subfield and merging duplicate
fields in every sender and terminal set preserves detection on every
dictionary. In particular, no method basis for the four mechanisms of
Definition~\ref{def:costs} contains two fields of the same characteristic.
\end{corollary}
\begin{proof}
Fix a set of published words and a field \(K\) of characteristic \(p\).
The initial generators have coefficients in \(\FF_p\). In each step of
Lemma~\ref{lem:trim}, the multiplier matrix also has entries in \(\FF_p\).
Row reduction over the prime field gives a basis of the outside kernel
that remains a basis after extension to \(K\). The same is true of a
basis of the span after adjoining the inside images. Thus at saturation
\[
 U_{K,D}(F;P)=\operatorname{span}_{K} U_{\FF_p,D}(F;P).
\]
Membership of a coordinate word is a rank test on prime-field matrices
and has the same answer in both fields. Induction over the batches,
or iteration to stabilization, proves the first claim. Removing one of
two interchangeable fields therefore leaves each quantity in
Corollary~\ref{cor:four} unchanged. This proves the second claim.
\end{proof}
This argument concerns the dictionary test and polynomial feasibility.
It makes no assertion of equality of the exact line costs.

\section{Failure and projection}\label{sec:dual}

A failure certificate for a fixed dictionary can also be stated without any saturation sequence.
The following form uses only vector equalities, nonvanishing of selected vectors, and
implications about zero labels. The equations for products outside the dictionary ensure that two
copies of a product such as \(xyz\) in Section~\ref{sec:dict} receive
the same label for a given multiplier. They must cancel in the target
space whenever they cancel in the original product.

\Needspace{13\baselineskip}
\begin{theorem}[Vector labels for nondetection]\label{thm:dual}
Let $M=|D|$ and fix a width cap $B$. For unrestricted exchange, $D$ fails to detect if and only
if for each field $K$ there are vectors $v_{K,m}$ indexed by $m\in D$ in a $K$-space of
dimension at most $M$, and linear operators $T_{K,h}$ on that space indexed by $h\in H_D$,
satisfying the following conditions.
\begin{enumerate}
\item Every available input generator $\sum_m c_m m$ has $\sum_m c_m v_{K,m}=0$. The vector $v_{K,1}$ is nonzero.
\item For every $h\in H_D$ and $m\in D$,
\begin{equation}\label{eq:sparse-matrix}
 T_{K,h}v_{K,m}=
 \begin{cases}
 0,&hm=0,\\
 v_{K,hm},&hm\in D,\\
 u_{K,h,hm},&hm\ne0,\ hm\notin D .
 \end{cases}
\end{equation}
Here $hm$ denotes the reduced product, and the last vectors are auxiliary labels in the same
space. For fixed $K,h$ there is a \emph{single} label for each distinct outside product,
regardless of how many columns give that product.
\item For each $m\in D_B$ the truth of $v_{K,m}=0$ is independent of $K$.
\end{enumerate}
For a prescribed schedule take a separate copy of the labels and operators for each $(K,j)$,
$0\le j\le t$. Keep the homogeneous input and product equations at every stage. Replace all
constant nonvanishing requirements by the single terminal condition $v^t_{K,1}\ne0$ for every
$K\in A_*$. Other stages and fields may use the zero space. Replace item~\textup{(iii)} by
\begin{equation}\label{eq:sparse-time-labels}
 v^j_{K,m}=0\quad\Longrightarrow\quad v^{j'}_{L,m}=0
 \quad
 (m\in D_B,\ j<j'\le t,\ K\in A_{j+1},\ L\in S).
\end{equation}
For $j<t$ the index $j$ refers to the space just before batch $j+1$,
and $j=t$ to the final test. The implication concerns all later stages
because a published premise remains available. These conditions
characterize scheduled nondetection. Allowing larger finite-dimensional spaces does not change either criterion.
\end{theorem}
\begin{proof}
Extend $m\mapsto v_{K,m}$ linearly to $V_{K,D}$, suppressing stage indices. If $hf\in V_{K,D}$,
every outside product has total coefficient zero. Its contributions on the right
of~\eqref{eq:sparse-matrix} therefore cancel. The label of $hf$ equals the image under $T_{K,h}$
of the label of $f$. Thus the linear kernel is native closed. The remaining conditions include
all required input equations and transfers, so the least synchronized spaces lie in these
kernels. For a schedule, induction uses~\eqref{eq:sparse-time-labels} to include every earlier
publication. Nonvanishing of the required constant labels precludes detection.

For necessity let $W$ be the actual native space at the given field and stage, or the actual
stabilized space in the unrestricted case. Take $v_m=\pi(m)$ for the quotient $\pi:V_{K,D}\to
V_{K,D}/W$. Fix $h$. The key inclusion is
\[
 (hW)\cap V_{K,D}\subseteq W,
\]
which follows from~\eqref{eq:closure} for an arbitrary member of $W$. Consequently $\pi$ extends
to a linear map $\widetilde\pi_h$ on $V_{K,D}+hV_{K,D}$ annihilating $hW$. First send $f+hw$ to
$\pi(f)$ for $f\in V_{K,D},w\in W$, and then extend linearly. Define
\[
 T_h\pi(f)=\widetilde\pi_h(hf).
\]
This is well defined since $\widetilde\pi_h(hW)=0$. Use $\widetilde\pi_h(c)$ as the outside
label at product $c$. This proves all product equations. Publication of every eligible zero word
gives exactly the required zero implications. The quotient dimension is at most $M$. This
construction also proves the dimension bound whenever a larger witness exists, by the
sufficiency already shown.
\end{proof}

The outside labels may depend on $h$. Equating them across different multipliers would impose an
extra compatibility condition. Omitting the equalities for repeated products of a single
multiplier would instead lose the ability to reason about cancellation in~\eqref{eq:closure}.
For unrestricted communication a size lower bound can now be expressed by requiring a
simultaneous vector obstruction for every dictionary below the proposed size. For schedules,
equality of all zero sets within a stage would be too strong.

\subsection{Disjoint variables}
The argument below adapts the product of reduction operators in
Hakoniemi~\cite[Theorem~3]{Hak}. For our transfer rule we only need to
decide when a single tensor of two labels vanishes. No comparison of
nonzero coefficients between fields is used.

Let $F_X\sqcup F_Y$ denote conjunction on disjoint Boolean variable sets. For a dictionary $D$
on the union let $D_X,D_Y$ be its projections, obtained by deleting all factors on the other
side. This is a map of words. It need not be an algebra homomorphism, since projecting off a
conflicting bit can remove the conflict. In general $D$ can omit most of $D_XD_Y=\{ab:a\in D_X,\
b\in D_Y\}$.

\begin{theorem}[Projection and independent minimum law]\label{thm:projection}
For a common $\xi$ (a schedule or unrestricted exchange) and a common cap $B$, if $D$ detects on $F_X\sqcup
F_Y$, at least one projected dictionary detects on its own input. In particular
\begin{equation}\label{eq:sparse-tensor}
 \ddc_{\xi,B}(F_X\sqcup F_Y)
   =\min\{\ddc_{\xi,B}(F_X),\ddc_{\xi,B}(F_Y)\}.
\end{equation}
This holds also with a common cap on $d(D)$ in all three minima, and for any finite number of
independent components. When the dictionary is the full rectangle $D_XD_Y$, in every field and
stage the native space on the conjunction is exactly
\begin{equation}\label{eq:sparse-rectangle}
 W_X\otimes V_{K,D_Y}+V_{K,D_X}\otimes W_Y ,
\end{equation}
where $W_X,W_Y$ are the respective native spaces at that stage. The same equality holds at unrestricted stabilization.
\end{theorem}
\begin{proof}
Use the quotient labels in the proof of Theorem~\ref{thm:dual} on the two projections. These
labels satisfy the input, product and transfer conditions even at a stage where a constant has
vanished. For each retained $m=ab$ use the tensor $v^X_a\otimes v^Y_b$ over the current field.
For the multiplier $1$ choose the identity operator on each factor, as allowed by the product
equations. A multiplier $h$ factors as $h_Xh_Y$ with $h_X\in H_{D_X}$ and $h_Y\in H_{D_Y}$,
including the possibility $1$. Use the tensor of the two multiplication operators. For a nonzero
product $c=hm$, its two projected words determine the two output vectors uniquely
by~\eqref{eq:sparse-matrix}, whether the respective words are inside or outside their own
dictionaries. Their tensor supplies the outside label if $c\notin D$. Thus all collisions of
outside products are respected, including those caused by a missing corner of the rectangle. A
conflicting factor gives zero.

Every available input generator comes from one component and is tensored with the other
constant. A pure tensor over a field vanishes exactly when at least one factor vanishes. If
$ab\in D_B$, each projected word has length at most $B$, so its zero label propagates according
to the component communication rules. This establishes transfer for the global labels,
including~\eqref{eq:sparse-time-labels}. The ambient tensor dimension may exceed $|D|$, as
permitted by Theorem~\ref{thm:dual}. If both components fail to detect, all required terminal
tensors of constants are nonzero. Hence the conjunction fails as well.

For any dictionary the same argument places the global native space inside the kernel of the
tensor of the two quotient maps restricted to $V_{K,D}$. On a full rectangle this kernel
is~\eqref{eq:sparse-rectangle}, as is seen by taking bases adapted to $W_X,W_Y$. Conversely each
component computation embeds with the other factor equal to $1$, including each permitted
publication at its own stage. This follows inductively since all its generators, multipliers and
products are still available. Multiplying $w_X\otimes 1$ by $1\otimes b$ for each $b\in D_Y$ is
now allowed and supplies $W_X\otimes V_{K,D_Y}$. The other summand follows in the same way. This
proves equality even with a message cap, since these last products are native computations.

Finally a detecting dictionary of a single factor embeds by adjoining the empty word on the
other side, with no increase in cardinality or width. Projection cannot increase either
quantity. Together these observations prove the minimum formula and its variants by iteration.
\end{proof}

\Needspace{11\baselineskip}
\section{One clause between two fields}\label{sec:example}

We return to the example suggested in the introduction. The sender and
recipient may exchange a single Boolean exclusion. To measure its effect
we keep the dictionary fixed throughout.

\begin{theorem}[A fixed dictionary with two complementary exclusions]\label{thm:example}
There is a CNF \(F\) with \(17\) bits and \(77\) clauses of width at most
four and a dictionary \(D\) of \(419\) words with the following properties.
Neither \(\FF_2\) nor \(\FF_3\) detects on \(D\) alone. Either field can
send one unit clause in the first batch so that the other field detects
on \(D\) at termination. Thus, for this dictionary, one batch and width
one suffice and each is necessary.
\end{theorem}

\subsection{Construction and the two messages}
Use a shared bit \(p\), six edge bits \(a_e\) of a complete graph on
four vertices, and ten edge bits \(b_e\) of a separate complete graph
on five vertices. The four star constraints on the first graph are
\begin{equation}\label{eq:K4}
 \sum_{e\ni v}a_e\equiv [v=1]p\pmod 2,\qquad v=1,2,3,4 .
\end{equation}
On the second graph impose one integer equation for every triangle \(T\),
\begin{equation}\label{eq:K5}
 \sum_{e\subseteq T} b_e=1+2[T=\{1,2,3\}]p .
\end{equation}
Only the distinguished row in each graph includes \(p\) in its scope.
For each row forbid every violating Boolean tuple by a clause. Let \(D\)
be the union of all words on each individual row scope, including partial
words. The clause count is \(3\cdot4+8+9\cdot5+12=77\).
Two distinct scopes share at most one bit. There are twelve scopes of
size three and two of size four, whence
\[
 |D|=1+2\cdot17+12(3^3-1-6)+2(3^4-1-8)=419 .
\]

On a single scope each word can be expanded modulo the native space
as the sum of its complete extensions. Indeed, multiply a complement
equation by the current word and refine one bit at a time. All required
words are present. A linear combination vanishing on all allowed tuples
therefore lies in the space, since the remaining complete words are
forbidden generators. Over \(\FF_2\), summing~\eqref{eq:K4} cancels the
edge terms and gives \(p=0\). Over \(\FF_3\), each edge in~\eqref{eq:K5}
occurs three times, so summation gives \(10+2p=0\), hence
\(p=1\) and \(\bar p=0\) by the complement equation. Publishing the word \(p\)
sends the clause \(\neg p\). Publishing \(\bar p\) sends the clause \(p\).
Either recipient can then derive \(1\).

\subsection{A local test for failure}
We prove the negative assertions using linear functionals. In the next
lemma, each constraint has a nonempty scope, every bit belongs to a
scope, and the dictionary consists of all words supported in some
scope. As above the input gives the complete forbidden tuples.

A \emph{weight family} \(w\) assigns a field element to each allowed
tuple in each row, with zero weight on forbidden tuples. All rows must
have the same total mass, and the marginals on each pairwise overlap
must agree. Marginals are obtained by summation. We allow signed
weights and mass zero. For a word \(u\) let \(L_w(u)\) be the sum of the
weights of the tuples extending \(u\) in any row containing its bits.
Consistency makes the resulting linear functional well defined.

\Needspace{10\baselineskip}
\begin{lemma}[Extension of local weights]\label{lem:weights}
Suppose there exists a consistent weight family of mass one. For every
consistent family \(w\) and nonempty word \(h\in D\) on a set \(H\) specifying
values \(\alpha\), suppose there is a consistent family \(w'\) such that
\begin{enumerate}
\item on every row containing \(H\), its weights equal the original
weights restricted to the event \(\alpha\), with no normalization,
\item on each row meeting \(H\), every tuple with nonzero new weight
agrees with \(\alpha\) on the intersection.
\end{enumerate}
Then this field alone does not detect on the dictionary.
\end{lemma}
\begin{proof}
Let \(W\) be the intersection of the kernels of all \(L_w\).
It contains the input generators and excludes \(1\). To check
\eqref{eq:closure}, let \(f\in W\) and \(hf\in V_{K,D}\).
All singletons lie in \(D\), so \(H_D=D\). For \(h=1\) the claim is
immediate. For \(h\ne1\) set
\(g=\res f\alpha\), regarding it as a polynomial on the remaining bits.
In the reduced algebra \(hf=hg\). Multiplication by \(h\) is injective
on the basis words avoiding \(H\), since the factors on \(H\) can be
deleted from their images. Thus for each word \(u\) remaining in \(g\),
\(hu\) is in \(D\), and some row contains its entire support. Condition
\textup{(i)} gives \(L_w(hg)=L_{w'}(g)\) term by term. By
\textup{(ii)}, restriction to \(\alpha\) leaves the evaluation of \(f\)
by \(w'\) unchanged. Consequently
\[
 L_w(hf)=L_w(hg)=L_{w'}(g)=L_{w'}(f)=0 .
\]
This proves closure. With one field, publication adds no information.
\end{proof}

\Needspace{10\baselineskip}
\subsection{The two single-field obstructions}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:example}]
For \(\FF_3\) set \(p=1\) and set \(b_e=1\) precisely on edges within
the parts \(\{1,2,3\}\) and \(\{4,5\}\). This satisfies all triangle rows.
The remaining system is a parity constraint on each star of \(K_4\),
with one odd star. For \(\FF_2\) set \(p=0\) and all \(a_e=0\).
The remaining system requires exactly one selected edge on each
triangle of \(K_5\). In each case the restricted dictionary is exactly
the union of the local word sets of the remaining rows. By
Lemma~\ref{lem:restriction} it suffices to establish failure for these
two systems. Distinct rows within either system share at most one bit.
Thus consistency requires just a common mass and a common weight for
value one on each shared bit.

\rh{Stars over \(\FF_3\)} Initially give equal weight \(1/4\) to the
four allowed tuples on every star. For any prescribed mass and three
one-bit weights there is a unique distribution over the field on the
four allowed tuples of a parity row. The matrix with columns
\((1,u_1,u_2,u_3)^{\mathsf T}\) for these tuples has determinant
\(\pm2\), invertible in \(\FF_3\).

For \(H\) a single edge, restrict its two incident stars as required.
Their masses agree. Retain the prescribed one-bit weights from these
stars, assign an arbitrary one-bit weight to the remaining edge and
use the invertible matrices to fill the other stars. If \(|H|\ge2\)
there is just one containing star. For each of its allowed tuples
extending \(\alpha\), take unit mass at this tuple. At each other star
fix the shared edge accordingly and give weight \(1/2\) to each of
the two legal completions. The remaining edges have one-bit weight
\(1/2\) at both ends. Combine these families linearly using the
restricted weights on the containing star. Both conditions of
Lemma~\ref{lem:weights} follow.

\rh{Triangles over \(\FF_2\)} Write \(y_{ij}\) for the weight of value
one on edge \(ij\). These are the three individual tuple weights in
each triangle. Consistency with mass \(m\) is exactly
\[
 y_{ij}+y_{ik}+y_{jk}=m\qquad(i,j,k\ \text{distinct}).
\]
The all-ones choice has mass one since \(3=1\) in the field.
For a single edge, relabel the vertices so that \(H=\{12\}\) and restrict every
triangle containing \(12\). Their new total masses agree because the
old marginals agree on \(12\). Denote this common mass by \(m\) and
write \(y\) for the new one-bit weights. The only overlap between any
two restricted triangles is \(12\), where the restricted marginals still
agree. Put \(y_{kl}=m+y_{1k}+y_{1l}\) for \(k,l\ge3\), \(k\ne l\).
Triangles through \(1\) have the required mass by construction.
For triangles through \(2\) use \(y_{2k}=m+y_{12}+y_{1k}\).
On the remaining triangle the three copies of \(m\) sum to \(m\)
and the other terms cancel in pairs.

For \(|H|\ge2\) only one triangle contains \(H\). Treat its legal
completions separately as for the stars. Relabel so the triangle is
\(123\) and its chosen edge is \(12\). Assign \(y_{ij}=1\) for pairs in
the same part of \(\{1,2\},\{3,4,5\}\), and zero otherwise. Each triangle
has one or three same-part edges, hence mass one in \(\FF_2\).
Every triangle sharing an edge with \(123\) has exactly one same-part edge
and agrees with the chosen tuple on the shared bit. The triangle \(345\)
meets none of the three central bits. Taking the indicated linear
combination gives the required extension, including the zero family
when there is no legal completion.

Lemma~\ref{lem:weights} now rules out detection by either single field.
A width-zero batch can send only the empty clause, which would already
require detection in some field. A zero-batch schedule likewise fails.
\end{proof}

This separation is for a fixed dictionary. We make no claim about
its optimality or the cost of unrestricted PCR on this input.

\Needspace{17\baselineskip}
\subsection{Reproducing the finite calculation}
Exact elimination starting from the \(77\) forbidden words, \(17\)
complement equations and the indicated extra word gives the following
native spaces \(U\). The count \(|D\cap U|\) refers to individual words.
\begin{center}
\begin{tabular}{@{}ccrrccc@{}}
\toprule
Field & Extra word & \(\dim U\) & \(|D\cap U|\) &
 \(1\in U\) & \(p\in U\) & \(\bar p\in U\)\\
\midrule
\(\FF_2\)& none & 407 & 161 & no & yes & no\\
\(\FF_3\)& none & 412 & 262 & no & no & yes\\
\(\FF_2\)& \(\bar p\) & 419 & 419 & yes & yes & yes\\
\(\FF_3\)& \(p\) & 419 & 419 & yes & yes & yes\\
\bottomrule
\end{tabular}
\end{center}
Start \(U\) with the row span of these generators. For each \(h\in D\)
multiply a current basis of \(U\) by \(h\) using~\eqref{eq:ring}. Row reduce
the products with one column per word, putting outside columns first.
Adjoin to \(U\) the rows with zero outside part. Repeat sweeps to constant
rank, then count the coordinate vectors in the span. The proof of
Theorem~\ref{thm:example} is independent of these numerical checks.

\Needspace{7\baselineskip}
\section{Guarded choices and method bases}\label{sec:guard}
Throughout this section exchange is unrestricted, with no public width
cap. We give a counterpart of the independent minimum law for subproblems
selected by a fresh bit.

\begin{lemma}[Lifting under a guard]\label{lem:lift}
Suppose \(D\) detects \(H\), and \(g\) is a word on bits outside \(H\)
and \(D\). In a second instance using the same fields, suppose a dictionary
contains \(1\), all of \(gD\), and both
singleton words for every bit occurring in \(D\). Suppose that for
every input word \(m\in D\) of \(H\), the word \(gm\) belongs to every
stabilized space of the second instance. Then \(g\) also belongs to
every such space.
\end{lemma}
\begin{proof}
Multiply the available local complement equations by \(g\), which
belongs to \(gD\). For a step \(f\mapsto hf\) with \(h\in D\), use \(gh\)
as multiplier on \(gf\). The result is \(g(hf)\) since \(g^2=g\).
Whenever \(hf\) is supported in \(D\), its guarded version is supported
in \(gD\), including after cancellations. Single literal multipliers
work directly. Every local publication of \(m\) is simulated by
transfer of \(gm\). Induct over the local derivation inside the
stabilized spaces of the second instance. The detected constant gives
\(g\), which transfers to every field.
\end{proof}

\begin{proposition}[A binary selector]\label{prop:selector}
Let \(A,B'\) be CNFs, possibly sharing bits, and let \(z\) be fresh.
Define
\[
 F=\{\neg z\vee C:C\in A\}\ \cup\ \{z\vee C:C\in B'\}.
\]
Writing \(a=\ddc_S(A)\), \(b=\ddc_S(B')\), one has
\begin{equation}\label{eq:select}
 \max(a,b)\le \ddc_S(F)\le 2(a+b)-1 .
\end{equation}
An infinite cost on either side forces infinite cost for \(F\).
The upper bound can be attained.
\end{proposition}
\begin{proof}
For the lower bound restrict \(z\) to each value in turn. Fix any bits
that occur only in the inactive branch arbitrarily. Apply
Lemma~\ref{lem:restriction} to the resulting copy of the active branch.
For finite costs take minimum dictionaries \(D_A,D_{B'}\), and let
\(U\) be the union of the sets of bits occurring in them.
Lemma~\ref{lem:trim} gives \(2|U|\le a+b-2\). Use
\[
 \{1\}\ \cup\ zD_A\ \cup\ \bar zD_{B'}\
 \cup\{x_i,\bar x_i:i\in U\}.
\]
The two lifted tests give \(z\) and \(\bar z\), and the complement
equation gives \(1\). The size is at most \(1+a+b+2|U|\).

For equality take \(A=\{x,\neg x\}\) and \(B'=\{y,\neg y\}\)
with \(x\ne y\). Each has minimum three. All four guarded clauses are
essential, since deleting any one allows a satisfying choice of branch
and bit. A detecting dictionary must therefore retain all four distinct
length-two words. A minimum also contains the six singleton words
and \(1\). This gives \(11=2(3+3)-1\).
\end{proof}

\begin{corollary}[Bases under a selector]\label{cor:bases}
Let \(\boldsymbol A,\boldsymbol B\) be two polynomial-length families
with the same parameter, and form \(\boldsymbol F\) by the selector
above. For \(C\in\{\mathrm{int},\mathrm{hyb}\}\),
\[
 \Base_C(\boldsymbol F)=
 \min\nolimits_{\subseteq}
 \{U\cup V:U\in\Base_C(\boldsymbol A),\ V\in\Base_C(\boldsymbol B)\}.
\]
\end{corollary}
\begin{proof}
By~\eqref{eq:select} and Corollary~\ref{cor:four}, the feasible family
is the intersection of the two upward-closed families. Membership
requires containing a basis from each. Take the minimal unions.
\end{proof}

The minimum in~\eqref{eq:sparse-tensor} is pointwise in the
input parameter. A polynomial bound on a pointwise minimum need not give
a polynomial bound on either sequence separately. The cheaper component
may change with the parameter. If each infeasible set has eventually
superpolynomial dictionary cost on its respective family, then for two
disjoint families the feasible family of the conjunction is their union.
Indeed the minimum of two eventually superpolynomial costs is still
eventually superpolynomial.

\Needspace{9\baselineskip}
\section{Local tests for path presentations}\label{sec:path}

\subsection{Assigning clauses to blocks}
Partition the bits into nonempty blocks \(X_v\), \(v\in V\), with
\(V\ne\varnothing\). We have already handled an empty input clause,
so assume there is none. Write \(C[v]\) for the literals of \(C\)
in the block \(X_v\), viewed as a clause. An \emph{allocation} \(o\)
assigns each clause to a block in which its piece is nonempty. Set
\begin{equation}\label{eq:allocation}
 H_v(o)=\{C[v]:o(C)=v\},\qquad
 \Lambda_{\xi,B}(F;X)=\max_o\min_{v\in V}\ddc_{\xi,B}(H_v(o)).
\end{equation}
An empty list of clauses is satisfiable and has cost \(+\infty\).
If \(F\) is satisfiable, assigning every clause to a block with a true
literal makes all the local systems satisfiable. Conversely local
solutions for one allocation concatenate to a solution of \(F\).

\begin{theorem}[A lower bound for every partition]\label{thm:allocation}
If \(D\) detects \(F\), then for every allocation \(o\) some projected
dictionary \(D_v\) detects \(H_v(o)\) under the same communication
rule and cap. In particular,
\[
 \Lambda_{\xi,B}(F;X)\le \ddc_{\xi,B}(F).
\]
\end{theorem}
\begin{proof}
Suppose all the projected tests fail. For each field and each stage,
label a retained word by the tensor of the quotient labels of its
block projections. Use the tensor of the corresponding multiplier
operators. As in Theorem~\ref{thm:projection}, projections of a nonzero
product determine the output for each fixed multiplier, including
outside products. Conflicting products give zero. The constant survives
at each required terminal test. A zero label has a zero factor,
and projecting does not increase length, so the transfer conditions
hold with the original cap and timing.

For a retained input word \(P_C\), its projection to \(v=o(C)\)
is the word of an actual clause of \(H_v(o)\) and belongs to \(D_v\).
That factor therefore vanishes. Each available complement equation
is killed in its own block, with constant factors elsewhere. This gives
the obstruction of Theorem~\ref{thm:dual}, contradicting detection.
\end{proof}

With every block a singleton, an inconsistent CNF without an empty
clause has \(\Lambda_{\xi,B}=3\). Every allocation must put opposite
units together somewhere and their minimum is three. Example~\ref{ex:divisors}
shows that the global cost can still grow. A converse needs information
about the way clauses meet different blocks.

\subsection{An exact local threshold}
For the rest of this section take \(\xi=S\), \(B=\infty\), and abbreviate
\(\Lambda_{S,\infty}(F;X)\) by \(\Lambda\). The next result identifies
the exact allocation bound and then compares it with the global optimum.
These two numbers can differ.
Let a finite rooted directed acyclic graph have one block \(X_v\) per
vertex. Place a possibly empty list \(A_v\) of terminal clauses on
\(X_v\) at \(v\). Each edge \(vu\) carries a nonempty list \(G_{vu}\)
of guard clauses on \(X_v\). All listed clauses are nonempty and
nontautological. Every vertex is reachable from the root and has a
path of length at least zero to a terminal clause.

A path clause is obtained by following a path from the root, taking
one guard per edge and one terminal clause at the last vertex, and
forming their disjunction. A path may stop at any vertex with an
available terminal clause. The input \(F\) lists \emph{all} such clauses
explicitly, with duplicates removed. Two parents of the same vertex
use the same child bits. Let \(L\) count literal occurrences in this
explicit CNF. The graph is a description of a structural property of
the input and imposes no rule on the proof.

At integer budget \(t\ge1\) visit vertices in reverse topological order.
Mark \(v\) exactly when
\begin{equation}\label{eq:mark}
 \ddc_S(Q_v(t))\le t,\qquad
 Q_v(t)= A_v\ \cup\!
 \bigcup_{vu:\,u\text{ marked at }t}G_{vu}.
\end{equation}
The marked set grows with \(t\) by induction, since extra clauses can
only decrease cost. Let \(t_*\) be the first budget marking the root,
or infinity. Let \(p_v\) be the number of distinct false words of
prefixes reaching \(v\), before any local choice there. The root has
the empty prefix. Marking uses local decision tests for the existence
of a dictionary of size at most \(t\). Checking a given dictionary is
polynomial, but the marking rule presupposes answers to the existence tests.

\begin{theorem}[Path threshold and additive construction]\label{thm:path}
For the above presentation on \(n\) bits,
\begin{equation}\label{eq:path}
 t_*=\Lambda\le\ddc_S(F)\le 1+2n+t_*\sum_v p_v,
 \qquad \sum_v p_v\le L .
\end{equation}
For finite \(t_*\), the last term in the upper bound can be replaced by
\(\sum_{v\ {\rm marked}}p_v |D_v|\), where \(D_v\) is any detecting
dictionary for \(Q_v(t_*)\). Consequently a polynomial bound on the
common marking budget is necessary and sufficient for polynomial
flat or hybrid cost on families of these explicit inputs. Here the
bounds are polynomial in \(N\), or in a common family parameter \(m\)
for which \(N\le (2+m)^{O(1)}\).
\end{theorem}
\begin{proof}
\textbf{If the root is unmarked.}\enspace Choose a generating path for each written
clause. Assign the clause to the tail of the first edge entering a marked
vertex. If no such edge occurs, assign it to the terminal vertex. Each
receiving vertex is unmarked and receives a subset of \(Q_v(t)\).
It follows that every receiving block has cost greater than \(t\).
All other blocks have infinite cost. Hence \(\Lambda>t\).

\rh{If the root is marked} Suppose an allocation makes every local cost
greater than \(t\). At each marked \(v\), some clause of \(Q_v(t)\)
is absent from \(H_v(o)\), since otherwise \(D_v\) of size at most \(t\)
for \(Q_v(t)\) would also detect \(H_v(o)\). Starting at the root, choose
such a missing clause. Stop if it is terminal. Otherwise follow an edge
to a marked child for which it is a guard. Acyclicity forces eventual
termination. The resulting path clause belongs to \(F\). Each of its
nonempty pieces is the chosen missing clause at the corresponding
vertex, because the blocks are disjoint and no vertex repeats. There is
no block to which it could have been allocated. This contradiction gives
\(\Lambda\le t\). Together the two budget tests give \(t_*=\Lambda\),
including infinity, and Theorem~\ref{thm:allocation} gives the lower bound.

\rh{Constructing one dictionary} When \(t_*<\infty\), take \(1\), all
singletons, and \(gD_v\) for each marked vertex and every prefix word \(g\)
reaching it. In reverse order prove that each of these prefixes belongs
to every stabilized space. For a local terminal clause \(C\) used by
\(D_v\), \(gP_C\) is an actual input word. For a used guard \(C\) to a
marked child, \(gP_C\) is a prefix already proved at that child.
Lemma~\ref{lem:lift} now gives \(g\). At the root this is \(1\).
Counting the words gives the refined bound and hence~\eqref{eq:path}.

\rh{Counting distinct prefixes} Fix a topological order. Extend any
prefix reaching \(v\) to a full path clause. Projecting this clause
onto blocks strictly before \(v\) recovers precisely the prefix.
Thus the pair of the written clause and \(v\) determines the prefix,
even if clauses have been deduplicated. Each such pair can be charged
to one occurrence in \(X_v\), since the local choice is nonempty.
This proves \(\sum_v p_v\le L\). The feasibility assertion follows
from Theorem~\ref{thm:size} and Proposition~\ref{prop:flatten}.
\end{proof}

\subsection{Why the sum over prefixes matters}
Let the root have \(w\ge1\) selector bits, no terminal clauses and just
one edge to a child. The edge carries all \(2^w\) clauses excluding the
respective selector assignments. The child has a single block of
\(r\ge1\) bits, shared by all the prefixes. Its terminal list is
\[
 x_1,\qquad \neg x_i\vee x_{i+1}\quad(1\le i<r),\qquad \neg x_r .
\]
Thus \(n=w+r\), \(p_{\rm root}=1\) and \(p_{\rm child}=2^w\).
The child has dictionary cost \(\Theta(r)\). All its clauses are
essential. Indeed, write \(x_0=1\) and \(x_{r+1}=0\) as boundary values.
Omitting the implication from \(x_i\) to \(x_{i+1}\) permits the sequence
that changes from one to zero at exactly that position. For the upper
bound keep \(1\), all singleton words and the clause words. From
\(\bar x_i=0\) obtain \(x_i-1=0\), multiply by \(\bar x_{i+1}\) and
use \(x_i\bar x_{i+1}=0\) to advance.

Once the child is marked, the root has cost \(\Theta(2^w)\). All guards
are essential. A dictionary with all assignment prefixes in a fixed bit
order and all singletons suffices. The full assignment words are
forbidden, and the complement equations combine pairs of extensions
to eliminate the last bit. The threshold is therefore
\(t_*=\Theta(\max\{r,2^w\})\).

Each of the \(2^w(r+1)\) path clauses is essential. To violate just one,
choose the selector assignment excluded by its guard and the sequence
violating just its terminal clause. Hence all their false words are
required. The refined upper bound in Theorem~\ref{thm:path} matches this
lower bound up to a constant, giving \(\ddc_S(F)=\Theta(2^w r)\).
For \(r\ge2^w\), the number of variables and the sum of the two local
costs are both \(O(r)\). The factor \(2^w\) comes entirely from distinct
prefixes reaching the same child.

\Needspace{8\baselineskip}
\section{Scope of the criteria}\label{sec:end}
For a fixed proof mechanism, a method basis records which characteristics
suffice for polynomial cost, up to the choice of a field of each
characteristic. Projection relies on the transfer of individual exclusions.
A general polynomial identity need not survive a change of characteristic.

The local threshold measures the largest attainable minimum over clause
allocations. Given local witnesses, the prefix construction builds one
global dictionary without repeating the cost conversion at every level.
The bound uses the length of the explicit CNF. It gives neither an efficient
search for minimum local dictionaries nor a polynomial size bound in
the length of a succinct graph alone.

\clearpage
\phantomsection\addcontentsline{toc}{section}{Funding}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\phantomsection\addcontentsline{toc}{section}{AI use declaration}
\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\Needspace{9\baselineskip}
\begingroup
\small
\phantomsection
\endgroup
\end{document}